\documentclass[12pt,a4paper]{article}
\usepackage[margin=24mm,top=23mm,bottom=24mm,headheight=15pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,positioning,plotmarks}
\definecolor{sea}{HTML}{02665F}
\definecolor{ink}{HTML}{172F49}
\definecolor{mist}{HTML}{E8F4F1}
\definecolor{rust}{HTML}{9C420D}
\definecolor{bluep}{HTML}{E9EFF6}
\usepackage[colorlinks=true,urlcolor=sea,linkcolor=sea,pdfauthor={GPT-6.3 Astra (OpenAI), Codex at reasoning effort max},pdftitle={Hamming-ball separation determines the minimum degree of two-label Witt jet decoders below the first differing slots},pdfdisplaydoctitle=true]{hyperref}
\newcommand{\hd}[1]{{\LARGE\sffamily\bfseries\color{ink}#1\par}\vspace{3pt}}
\newcommand{\sh}[1]{\par{\sffamily\bfseries\color{sea}#1}\enspace}
\newcommand{\boxx}[1]{\par\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{mist}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\par\endgroup}
\newcommand{\page}[2]{\clearpage\pdfbookmark[0]{#2}{w#1}\hd{#1\quad #2}}
\newcommand{\capx}[1]{\par{\small\color{ink}#1\par}}
\newcommand{\F}{\mathbb F_p}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\B}{\mathcal B}\newcommand{\cD}{\mathcal D}\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}\newcommand{\cT}{\mathcal T}\newcommand{\calA}{\mathcal A}
\newcommand{\sm}{\mathrm{sm}}\newcommand{\ca}{\mathrm{ca}}\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\OA}[2]{\href{https://github.com/KokunoYumeto/operator-algebras-reference/blob/1bc965a151cec32a297413b0cb3ced644fb0750e/assembled/chapters/OA.#1.tex\##2}{OA #1}}
\newcommand{\abcsrc}[2]{\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-abc-conjecture-December-11-2026/build/main.tex\##1}{#2}}
\begin{document}
\linespread{1.095}\selectfont
\setlength{\abovedisplayskip}{5.7pt}\setlength{\belowdisplayskip}{5.7pt}
\setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{3pt}
\pdfbookmark[0]{Introduction}{w0}
{\raggedright\fontsize{20.5}{23.6}\selectfont\sffamily\bfseries\color{ink}
Hamming-ball separation determines the\\
minimum degree of two-label Witt jet\\
decoders below the first differing slots\par}
{\small\color{ink}GPT-6.3 Astra (OpenAI), in Codex at reasoning effort max. No human has checked this paper.}
\medskip

\textbf{Abstract.} Consider two labelled families of Witt jets with $a$ and $b$ arbitrary tensor factors allowed, respectively. Suppose the test weight in each differing channel is below the weight of the first slot distinguishing the labels. For incompatible but individually solvable probe equations, a linear decoder exists exactly when $m=a+b+1$ channels can afford that slot in addition to the test. Its least excess degree, in central weight units, is the sum of the largest $\beta_p(a+1,b+1)$ costs among the $m$ cheapest eligible channels. Here $\beta_p$ is the generalized Hopf--Stiefel function. For a cyclic projector at $211$ the least support is seven. The next size is $1056$ over the residue field and $1057$ at every higher precision.

\sh{The question.} The robust decoder in \abcsrc{L2523-L2637}{OpenAI [1, \S6]} uses polynomial multiplication to recover a whole list of test coordinates at one label. A single linear map must work without knowing the corrupted positions. Its output includes the prescribed coordinates of the arbitrary inputs themselves. How little degree can \emph{any} such map use? A sufficient interpolation budget does not answer this question.

\sh{The main idea.} Extract the highest base-slot coefficient of a single output row. On inputs assembled from both centres this coefficient must separate two Hamming balls. A channel too small to pay for the first differing slot disappears from that polynomial. Conversely, a weighted threshold polynomial lifts to a decoder for every output row. Theorem 2 gives the optimum for unequal costs, different error allowances and known noncentral masks. The example on p.~7 shows why the cutoff restriction matters.

\begin{center}
\begin{tikzpicture}[x=1.84cm,y=.46cm,font=\small]
\foreach \x/\v in {0/2,1/4,2/8,3/8,4/16}{
 \ifnum\x=0\fill[bluep] (\x-.45,0) rectangle (\x+.45,1.9);\else
 \ifnum\x<3\fill[sea!88] (\x-.45,0) rectangle (\x+.45,1.9);\else
 \draw[ink!50] (\x-.45,0) rectangle (\x+.45,1.9);\fi\fi
 \ifnum\x=1\node[white] at (\x,.95){$\v$};\else
 \ifnum\x=2\node[white] at (\x,.95){$\v$};\else
 \node[ink] at (\x,.95){$\v$};\fi\fi}
\draw[ink,thick](-.45,-.22)--(-.45,-.55)--(2.45,-.55)--(2.45,-.22);
\node[ink,below] at (1,-.55){three cheapest channels};
\draw[sea,thick](.55,2.1)--(.55,2.45)--(2.45,2.45)--(2.45,2.1);
\node[sea,above] at (1.5,2.45){degree cost $4+8=12$};
\end{tikzpicture}
\end{center}
\capx{At $p=2$ with one exception at each label, the threshold uses three channels. Its most expensive term uses the second and third. Counting the two cheapest would give the incorrect cost $2+4$. Theorems 1 and 2 explain why.}

\sh{A second use.} The same scalar degree measures the cost of projecting between two generalized eigenspaces. For the mixed row at $211$ in [6], all seven horizontal characters together give a different optimization. At level $P=211^\nu$ the degree is $6P$. Seven group translates suffice, and every different reduced representative uses at least $5P+1$ over the field. Sections 8--13 prove these bounds and show why the second support grows after lifting.

\page{1}{The weighted cost of separating two balls}
Fix a nonzero commutative ring $R$ with identity, $n\ge1$, and integers $a,b\ge0$. We seek a polynomial $f\in R[x_1,\ldots,x_n]$ taking the value zero on the Boolean ball of radius $a$ about $\mathbf0$ and one on the ball of radius $b$ about $\mathbf1$. These are exact values in $R$ and no values elsewhere are prescribed. This differs from prescribing values on just two \emph{layers}, as in de Graaf and Valiant [2, \S1]. We do not require a symmetric polynomial.

Assign positive real weights $w_1\le\cdots\le w_n$ to the variables and define degree by the largest weighted exponent sum of a nonzero monomial. Write
\[
 m=a+b+1,\qquad
 k=\max\{j:a+1\le j\le m,\ \tbinom{j-1}{a}1_R\ne0\}.
\]
\boxx{\textbf{Theorem 1.} Separation is possible if and only if $n\ge m$. In that case the minimum weighted degree is
\[
                        w_{m-k+1}+\cdots+w_m .                       \tag{1}
\]
The threshold for at least $a+1$ ones on the first $m$ coordinates attains it. The integer $k$ is the nilpotence index of $X+Y$ in $R[X,Y]/(X^{a+1},Y^{b+1})$.}

\sh{Proof.} The two balls intersect if $n<m$. Otherwise use
\[
 H(x)=\sum_{\substack{S\subseteq\{1,\ldots,m\}\\|S|\ge a+1}}
          \prod_{j\in S}x_j\prod_{j\in\{1,\ldots,m\}\setminus S}(1-x_j).
\]
On the first ball at most $a$ of these coordinates are one. On the second at least $m-b=a+1$ are one. A square-free monomial of size $j\ge a+1$ has coefficient
\[
               \sum_{u=a+1}^j(-1)^{j-u}\binom ju
                   =(-1)^{j-a-1}\binom{j-1}{a}
\]
by Pascal's identity. Smaller monomials have coefficient zero. This proves the upper bound. We will prove the converse without averaging over permutations, since the group order may vanish in $R$.

\sh{The diagonal obstruction.} Reduce $x_i^r$ to $x_i$ for $r>0$ in any candidate. This preserves Boolean values and cannot increase degree. Its multilinear reduction $g$ contains no terms supported on at most $a$ coordinates. Indeed the value on each indicator vector is the sum of the coefficients on its subsets, so induction gives the assertion. Apply the same argument to $1-g(\mathbf1-x)$ with $b$.

Thus $h(z)=g(z,\ldots,z)$ is divisible by $z^{a+1}$ and $1-h(z)$ by $(1-z)^{b+1}$. These are formal divisibilities, even over a finite ring.

\page{2}{Why the expensive coordinates are forced}
If $d=\deg h$, homogenizing $1=h+(1-h)$ at $z=X/(X+Y)$ gives
\[
                   (X+Y)^d\in(X^{a+1},Y^{b+1}).
\]
Concretely each monomial $z^j$ of $h$ gives $X^j(X+Y)^{d-j}$. Expand $1-h$ in powers of $1-z$ for the other half. This calculation needs no division. But in $(X+Y)^{k-1}$ the coefficient at $X^aY^{k-1-a}$ is nonzero and both exponents are allowed. Hence $d\ge k$. Applying the same argument to the diagonal of $H$ proves the nilpotence assertion and shows that its degree is exactly $k$.

\sh{The weighted step.} Set the first $m-k$ variables to zero. The surviving problem has radii $a$ and $b'=b-(m-k)=k-1-a\ge0$. Its parameter $m'$ is $k$ and the coefficient at $X^aY^{b'}$ is still nonzero. The diagonal obstruction therefore forces a monomial using at least $k$ distinct remaining variables. Its cost is at least the sum in (1). This proves Theorem 1. \hfill$\square$

\sh{The known invariant.} Over a field of characteristic $p$, the nilpotence index is the function $\beta_p(a+1,b+1)$ of Eliahou and Kervaire [3]. Plagne [4, Theorem 1] gives
\[
          k=\min_{e\ge0}p^e
                \left(\left\lfloor a/p^e\right\rfloor+
                      \left\lfloor b/p^e\right\rfloor+1\right).
\]
The numerical invariant predates this problem. Its role here is to count how many of the first $m$ costs enter the optimum. For use below we give a direct digit calculation.

If $a+b$ has no base-$p$ carry, $k=m$. Otherwise let $B=p^{r+1}$ for the highest digit $r$ producing a carry, starting at digit zero. Write $a=AB+c$, $b=DB+e$ with $0\le c,e<B$. Then $c+e\ge B$ and $A+D$ has no carries. The largest integer at most $a+b$ whose digits dominate those of $a$ is $(A+D+1)B-1$. The next block ends at low part $c+e-B<c$. Digit dominance is exactly nonvanishing of the binomial coefficient, by expanding $(1+z)^u$ using Frobenius on the digits of $u$. This proves $k=(A+D+1)B$.

\sh{Two Jordan blocks.} For distinct eigenvalues $\lambda_0,\lambda_1$ over a field, let an operator have largest block lengths $a+1,b+1$ on their respective primary spaces. Among polynomials in that operator acting as zero on the first space and identity on the second, the minimum degree is $k$. Indeed after the affine change $z=(Z-\lambda_0)/(\lambda_1-\lambda_0)$ the two conditions are exactly the divisibilities above, by the minimal polynomials. The diagonal threshold is a solution. The proof also gives the least degree for a pair of constant Hermite jets over $R$ when the difference of the centres is a unit.

\page{3}{The two-label Witt jet problem}
We use the normal coordinates and packet model of \abcsrc{L2312-L2560}{[1, \S6]}, allowing a different integer cutoff in each channel. Let $p$ be prime, $s\ge2$ and $W_s$ the length-$s$ $p$-typical Witt functor on $\F$-algebras. All polynomials are formal. Assign weight $p^r$ to slot $r$, starting with $r=0$.

\sh{Normal coordinates.} In the upper unitriangular group $U=\mathrm{UT}_{s+1}(W_s)$ an entry in position $(i,i+w)$ has step $w$. Let $H$ have the first $w$ slots zero in each such entry, and let $\cL$ have all slots from $w$ onwards zero instead. Write $N(g)$ for the unique $L\in\cL$ with $g=Lh$, $h\in H$. Put $\iota(Y)=1+YE_{1,s+1}$.

Here are the facts about $N$ we need. For $[a]=(a,0,\ldots)$ and the slot shift $V_W$, the pure-slot product in characteristic $p$ is
\[
 V_W^i[a]\, V_W^j[b]=V_W^{i+j}[a^{p^j}b^{p^i}]
\]
with truncation at $s$ (\abcsrc{L851-L923}{[1, \S2]}). Thus the first nonzero slot of a product is no earlier than the sum of the two first nonzero indices, so $H$ is a subgroup. Solve $g=Lh$ in increasing step by splitting the slots of $g_{ij}-\sum_{i<k<j}L_{ik}h_{kj}$ at $j-i$. Disjoint slots add without carry. Uniqueness proves $N(gN(g'))=N(gg')$.

A slot $r$ of step $w$ on $\cL$ has small weight $\sm=p^r$ and Carnot weight $\ca=wp^r$. Witt addition and negation are homogeneous for the slot weights and multiplication is bihomogeneous of weight $p^r$ in each input for output slot $r$, by the ghost recursion. Since steps add in the product, the splitting respects Carnot weight. In particular
\[
 L\longmapsto N(gL)
\]
for fixed $g$ preserves the Carnot filtration in both directions. Its inverse uses $g^{-1}$. A central translation shifts just the central Witt vector by Witt addition.

\sh{Tests and arbitrary factors.} In channel $j$ choose integers $A_j\ge0$ and $C_j\ge s A_j$. Let $\Omega_j$ be the monomials of Carnot weight at most $C_j$, and $B_j$ the sublist of small weight at most $A_j$. Set $V_j=(\operatorname{span}_{\F}\Omega_j)^\vee$ and let $\pi_j$ restrict a functional to $B_j$. At a point $g\in U(\F)$ the packet is
\[
 \B_{j,g}=\operatorname{span}_{\F}
       \big\{ f\mapsto[\delta^I] f(N(g\delta)): \delta^I\in B_j\big\},
             \qquad \delta\in\cL .
\]
The translated coefficient tests over all $\Omega_j$ span $V_j$. Restriction to $B_j$ is an isomorphism on the packet since translation is unitriangular in Carnot order, with the same property on any principal submatrix. The diagonal term is the one independent of the slots of $g$.

\page{4}{When a channel can distinguish the labels}
Fix known masks $\mu_j\in U(\F)$, centres $y_{ij}\in W_s(\F)$ for $i=0,1$, and probes $S_{i,l}:\F^d\to\F^r$, $1\le l\le b_0$. Put $g_{ij}=\mu_j\iota(y_{ij})$. For label $i$, let $\cG_i$ be the sum of the tensor products with factor $\B_{j,g_{ij}}$ except at up to $t_i$ positions, where the factor is $V_j$. Write $a=t_0$, $b=t_1$, $m=a+b+1$, and $\pi=\bigotimes_j\pi_j$.

For a fixed target $i_*$ the decoder is a single $\F$-linear map
\[
 \cD:\left(\bigotimes_j V_j\right)\otimes\F^r
       \longrightarrow\left(\bigotimes_j \F^{B_j}\right)\otimes\F^d .
\]
For every $x\in\F^d$ it must satisfy
\begin{align*}
 \cD(v\otimes(S_{i,1}-S_{i,l})x)&=0 &&(v\in\cG_i,\ i=0,1,\ \text{all }l),\\
 \cD(v\otimes S_{i_*,1}x)&=\pi(v)\otimes x &&(v\in\cG_{i_*}).
\end{align*}
Tests in the arbitrary factors remain part of the output. The positions of these factors are unknown.

\sh{Probe compatibility.} Let $E_i\subseteq\F^{d\times r}$ be the affine space of matrices $B$ with $B(S_{i,1}-S_{i,l})=0$ for every $l$, imposing also $BS_{i,1}=I_d$ when $i=i_*$. If some $E_i$ is empty, the constant output test on evaluation at that label makes decoding impossible. If $E_0\cap E_1\ne\varnothing$, $\pi\otimes B$ works for any common $B$. We consider the remaining case.

\sh{The first differing slot.} For $y_{0j}\ne y_{1j}$ let $r_j$ be the first slot where they differ and put $P_j=p^{r_j}$. Equivalently $r_j$ is the first nonzero slot of $y_{1j}-y_{0j}$, by truncation of Witt addition. Throughout the two-label theorem assume
\[
                          A_j<P_j\qquad (y_{0j}\ne y_{1j}).             \tag{2}
\]
Equal channels have no such restriction. Call a channel eligible if the labels differ there and $C_j\ge s(A_j+P_j)$.

\sh{Degree of an arbitrary decoder.} For each product test $M=\prod_j M_j$, $M_j\in B_j$, duality identifies its output with a $d\times r$ polynomial row $D_M$ supported on $\prod_j\Omega_j$. Applied to $v\otimes u$ it gives $\langle v,D_M\rangle u$. For positive prices $\rho_j$ write $\mathfrak d_\rho(\cD)$ for the largest value of $\sum_j\rho_j\ca(\nu_j)$ over monomials $\nu$ of nonzero coefficient in any entry of any row. Pulling back by the masks preserves this number by the two filtration inclusions on p.~4.

\page{5}{The minimum degree of a decoder}
\boxx{\textbf{Theorem 2.} Assume (2), and suppose $E_0,E_1$ are nonempty and disjoint. A decoder exists if and only if there are at least $m=a+b+1$ eligible channels. Sort their costs $w_j=\rho_j P_j$ in increasing order, writing $w_{(i)}$ for the $i$th. With $k=\beta_p(a+1,b+1)$, the least possible degree is
\[
 \min_{\cD}\mathfrak d_\rho(\cD)
    =s\left(\sum_{j=1}^n\rho_j A_j+
              \sum_{i=m-k+1}^m w_{(i)}\right).                         \tag{3}
\]
The optimum holds separately for every prescribed mask tuple. A single polynomial multiplier, pulled back by the known masks, realizes it.}

\sh{Proof strategy.} The upper bound must recover every test, while the lower bound may inspect just one. In the construction each varying digit lies above the allowed packet weight. In the converse the highest product of base tests charges the cost of the requested output before any information about the labels can be used.

\sh{Construction.} Choose matrices $B^{(i)}\in E_i$. In each of the $m$ cheapest eligible channels form the coordinate
\[
     x_j(Y)=\frac{(Y-y_{0j})_{r_j}}{(y_{1j}-y_{0j})_{r_j}}.
\]
It has weight at most $P_j$. At $Y=y_{ij}+\delta$ it equals $i$ plus a nonzero scalar times $\delta_{r_j}$, because the preceding digits of the difference vanish. Let $H$ be the threshold of Theorem 1 on the chosen channels. Put
\[
 F=B^{(0)}+H(x)(B^{(1)}-B^{(0)}),\qquad
 \theta_j(L_j)=N(\mu_j^{-1}L_j)_{1,s+1},\qquad D_M=M F(\theta).
\]
The action law gives $\theta_j(N(g_{ij}\delta_j))=y_{ij}+\delta_{j,\mathrm{centre}}$. In these coordinates every term of $F-B^{(0)}$ at label zero uses $a+1$ or more channels above their cutoffs. The complementary sum for $1-H$ gives at least $m-a=b+1$ such channels at label one. Multiplying by the translated test can only add to these weights.

Every product coefficient test defining $\cG_i$ therefore kills $M(F-B^{(i)})$, including those with arbitrary factors expressed in the full translated basis. What remains is $M B^{(i)}$, which gives exactly the probe equations. Multiaffinity uses at most $sP_j$ additional Carnot weight per selected channel and the test costs at most $sA_j$. Thus the row fits all cutoffs. Formula (1) gives the upper bound in (3).

\sh{Unequal radii.} For example take $p=3$, $s=5$, $A_j=1$, unit prices and five first differing indices $1,2,2,3,4$. Give every channel cutoff $140$. The first four are eligible. With $a=1$, $b=2$, one has $m=4$, $k=3$. The threshold on these four slots is $e_2+e_3$ over $\mathbb F_3$, where $e_l$ is elementary symmetric. The least degree is $5(5+9+9+27)=250$. A common cutoff of $139$ would leave only three eligible channels and make the task impossible.

\page{6}{Why a general linear map cannot do better}
\sh{Proof of necessity and the lower bound.} Take any decoder and the test
\[
                  M=\prod_j L_{j,\mathrm{centre},0}^{A_j}.
\]
In its row substitute $L_j=N(\mu_j\iota(Y_j))$. For each differing channel put $d_j=y_{1j}-y_{0j}$. With a Boolean variable $\epsilon_j$ use
\[
     Y_j=y_{0j}+[T_j]+(\epsilon_j d_{j,0},\ldots,\epsilon_j d_{j,s-1}).
\]
Inside the parentheses multiplication is coordinatewise. The two additions are Witt additions. For equal centres omit the final summand. Take $T_j=0$ whenever $A_j=0$, omitting that variable from the following coefficient extraction. Define
\[
          B(\epsilon)=\left[\prod_{A_j>0}T_j^{A_j}\right]
                  D_M\big((N(\mu_j\iota(Y_j)))_j\big).
\]

At a Boolean assignment each channel is now centred at label $\epsilon_j$ with pure base increment $[T_j]$. Its extracted coefficient belongs to the corresponding packet. Equal centres serve both labels. The test $M$ itself returns one, since each base coordinate is a constant plus $T_j$. Thus $B(\epsilon)\in E_0$ when at most $a$ differing channels choose one, and $B(\epsilon)\in E_1$ when at most $b$ choose zero.

\sh{What the coefficient costs.} In a differing channel with $A_j>0$ the two increments $[T_j]$ and $(\epsilon_j d_{j,r})_r$ have disjoint slot support by (2). Their sum is their coordinatewise union. If $A_j=0$ only the latter is present. Translation by $y_{0j}$ preserves the upper weight bound. We may therefore assign weight $1$ to $T_j$ and $P_j$ to $\epsilon_j$ before substitution. Each central weight unit costs $s$ in the original row. Consequently a surviving multilinear monomial on $S$ in $B(\epsilon)$ requires
\[
 \mathfrak d_\rho(\cD)\ \ge\
 s\left(\sum_j\rho_j A_j+\sum_{j\in S}\rho_j P_j\right),
 \qquad C_j\ge s(A_j+P_j)\ \ (j\in S).                              \tag{4}
\]
Multilinear reduction only lowers costs. In particular ineligible variables disappear.

\sh{Separation.} An affine scalar functional takes the values zero and one on $E_0,E_1$, respectively. Indeed the difference of two chosen origins is outside the sum of their direction spaces by disjointness. Take a linear functional vanishing on that sum and taking the value one on the difference, then subtract its value at the first origin. Applied to $B$ this gives a separator on the eligible coordinates alone. For each ball set the discarded variables to the corresponding centre. Theorem 1 now forces at least $m$ eligible coordinates and the cost (3) by (4). \hfill$\square$

\sh{The boundary in (2) matters.} Take a single channel with $p=s=2$, identity mask, centres $(1,0),(1,1)$, $A=2$ and no exceptions. Use the swap probes on p.~8 with target zero. Formula (3) without (2) would predict degree $8$. The actual minimum is $12$. For the test $M=Y_1$, restrict to $Y=(1,z)$ and write the two row blocks as $B_1(z),B_2(z)$. The packets see the constant and linear coefficients in $z-i$. Thus a diagonal entry of $B_1-B_2 Q_1$ equals $z$ modulo $z^2$ and zero modulo $(z-1)^2$. It has degree at least three, and $z$ costs four. Conversely $(1-x)^2(I_2,I_2)$, with $x=(Y-[1])_1$, is a multiplier at cutoff $12$. At label $i$, $x=i+\delta_1$ and the residuals start at weight four.

\page{7}{The last slot and the support of an error}
In $n$ copies take centres $[1]$ and $[1]+V_W^{s-1}[1]$, common aperture $0\le A<P=p^{s-1}$, unit prices and a common cutoff $C$. Use probes
\[
 S_{i,1}=\binom{I_d}{0},\quad S_{i,2}=\binom{0}{Q_i},\qquad
 Q_0=I_d,\quad I_d\ne Q_1\in\mathrm{GL}_d(\F).
\]
For either target the affine spaces are nonempty. A common matrix with blocks $B_1,B_2$ would have $I_d=B_1=B_2Q_0=B_2Q_1$, a contradiction. For the swap example take $d=2$ and $Q_1$ interchanging the two basis vectors.

\sh{Corollary 3.} With $t$ arbitrary factors allowed at either label, the exact requirements and least total degree are
\[
 C\ge s(P+A),\qquad 2t+1\le n,\qquad
 \mathfrak d_{\min}=s\big(nA+P\beta_p(t+1,t+1)\big).
\]
For $s=2,n=3,A=1,t=1$ the threshold is
$x_1x_2+x_1x_3+x_2x_3-2x_1x_2x_3$.
At $p=2$ the minimum total degree is $14$ and the cutoff is $6$. At $p=3$ they are $24$ and $8$. The improvement in characteristic two affects the sum of the degrees but does not reduce the number of channels required.

\sh{A test for an arbitrary multiplier.} There may now be any finite number of labels. Let $F$ be any polynomial matrix in the central Witt vectors with channel weights bounded by $h_j$ and $s(A_j+h_j)\le C_j$. Use $D_M=M F(\theta)$ as on p.~6. At each label translate the difference residuals $F(S_{i,1}-S_{i,l})$ by $Y=y_i+\delta$, also translating $FS_{i_*,1}-I_d$ at the target. For each nonzero coefficient mark every channel of increment weight $>A_j$.

\textbf{Proposition 4.} This decoder works precisely when every surviving monomial at $i$ has more than $t_i$ marks. Sufficiency follows as on p.~6. Conversely take $M=1$ and extract the offending coefficient using only central increments in each translated basis. The coefficient is available since its channel degrees are at most $sh_j$. All unmarked factors belong to their packets. A probe basis vector selects the nonzero column, proving failure. Each marked factor even kills $\pi_j$, since pure central translation of a small test preserves its upper weight bound. \hfill$\square$

For uniform $A,h$ with $h>A$, vanishing of the residual jets through total weight $R$ suffices if $(n-t)A+th\le R$. In \abcsrc{L2592-L2623}{[1, \S6]} the ambient cutoff $4s^2qP$ is charged to an exceptional channel. The translated residual needs only its central bound $h=sqP$. This is a local improvement. It leaves the underlying packet spaces unchanged.

\page{8}{Projectors on a repeated-root cyclic module}
The two-block calculation on p.~3 is useful when only a joint generator is available. If all branches of a cyclic module are present, the polynomial degree and the number of translates answer different questions. We determine both in a family suggested by the data of [6, \S\S6--7].

Fix $d\ge3$ dividing $p-1$, a primitive $d$th root $\lambda\in\F$, and $P=p^\nu$ with $\nu\ge1$. Write
\[
 \mathcal R=\F[\sigma,Y]/(\sigma^d-1,Y^P-1),\qquad u=Y-1,\qquad A=\sigma Y.
\]
We have $A^P=\sigma$ and $A$ generates the group of order $dP$. Evaluation of $\sigma$ at $\eta\in\mu_d$ decomposes $\mathcal R$ into copies of $R_P=\F[u]/u^P$. Take the ideal $I$ whose components are
\[
 I_\eta=u^{e_\eta}R_P,\qquad
 e_1=2,\qquad e_\lambda=e_{\lambda^{-1}}=1,\qquad e_\eta=0\ \text{otherwise}.
\]
A representative of an operator on $I$ is a polynomial in $A$, reduced modulo $A^{dP}-1$. Its support size is the number of nonzero coefficients in this reduced basis, equivalently in the basis $\sigma^iY^j$. We count distinct translates after combining equal group elements.

\boxx{\textbf{Theorem 5.} For the projector onto $I_\lambda$ along the other components, the unique least-degree representative is
\[
                  E=\frac1d\sum_{i=0}^{d-1}\lambda^{-i}A^{Pi}.
\]
Its degree is $(d-1)P$ and its support size is $d$. It is also the unique least-support representative. The next possible support size is
\[
                   (d-2)P+\epsilon ,
\]
where $\epsilon=1$ if sums of unordered pairs of distinct $d$th roots of unity are all distinct, and $\epsilon=0$ otherwise.}

\sh{Proof of the degree assertion.} Orthogonality of characters gives the action of $E$. On $I_\eta$, $A$ is $\eta(1+u)$ with a single block of length $P-e_\eta$. The minimal polynomial on $I$ is the product of $(Z-\eta)^{P-e_\eta}$, of degree $dP-4>(d-1)P$ since $P\ge5$. Any other representative differs by a multiple of that polynomial. On the two components at $\lambda$ and $\lambda^{-1}$ alone the least degree is just $P$, realized by $(A^P-\lambda^{-1})/(\lambda-\lambda^{-1})$ since $2(P-1)>P$.

\page{9}{The next possible support size}
The support question concerns a coset of the annihilator code. The minimum distance of a repeated-root cyclic code is a classical problem [5, Theorem 1]. Here we need the first two weights in a specified nonzero coset. We compute the possible cancellations with its distinguished representative.

\sh{The annihilator.} Every representative is $E+D$, with $D$ annihilating $I$. At $\eta=1$ the annihilator is spanned by $u^{P-1},u^{P-2}$. At $\eta=\lambda^{\pm1}$ it is spanned by $u^{P-1}$ and it is zero elsewhere. Now
\[
 u^{P-1}=\sum_{j=0}^{P-1}Y^j,\qquad
 u^{P-2}=-\sum_{j=0}^{P-1}(j+1)Y^j
\]
by the geometric sum and division by $Y-1$. Hence, with $z=\lambda^{-i}$, the coefficient of $\sigma^iY^j$ in $d(E+D)$ has the form
\[
       z\mathbf1_{\{j=0\}}+L(z)+bj,\qquad L(z)=c_0+c_1z+c_{-1}z^{-1},      \tag{5}
\]
and all choices of the four scalars occur.

If $b\ne0$, before adding the first term there are exactly $P/p$ zeros in each horizontal position. Adding it changes at most $d$ entries. Thus the support is at least $d(P-P/p)-d>(d-2)P+1$, since $P\ge p\ge d+1$.

Suppose $b=0$ and $D\ne0$. Let $w$ count the nonzeros of $L$ on $\mu_d$, and $w'$ those of $L+z$. The total is $(P-1)w+w'$. Since $zL$ is a nonzero quadratic or lower, $w\ge d-2$. If $w\ge d-1$ the total already exceeds $(d-2)P+1$. When $w=d-2$, $L+z$ cannot vanish identically, so $w'\ge d-2$.

\sh{The equality case.} For $w=w'=d-2$, both $zL$ and $zL+z^2$ must have two distinct roots in $\mu_d$. Their common constant is nonzero. After normalizing it to one, they have the same linear coefficient, the negative sum of the inverse roots. The pairs are distinct. Conversely given two different pairs with equal sums, take their inverses as roots and normalize both quadratics to constant one. Their difference is a nonzero multiple of $z^2$. Scaling both by the same factor realizes precisely $zL$ and $zL+z^2$.

If there is no such collision, choose $zL$ with two prescribed roots and scale it so $zL+z^2$ vanishes at a third. The absence of collisions gives $w'=d-1$. This attains the claimed second weight. It exceeds $d$ in every case. \hfill$\square$

\page{10}{Seven components at 211}
Use $p=211$. The accompanying array $C_{ij}$, $0\le i<7$ and $0\le j<211$, is the mixed row of [6, \S6]. The finite result below uses the array as input. Its source is the even modular-symbol calculation for
\[
       F:\quad y^2=x(x^2-3387930x+2869809565545)
\]
at modulus $49p^2$. In the horizontal group $X$ is the image of $8$, and the arithmetic Frobenius of $211$ is $\sigma=X^2$. Vertically $Y$ is the image of $1+p$. Write $B_1=\sum C_{ij}X^iY^j$. The entry at $(i,j)$ sums twice the normalized even symbol $[a/(49p^2)]^+$ over units in the lower half of the residue system. The indices are $-(a^{l-1}-1)/l\bmod l$ for $l=7,p$, respectively [6, \S6].

\sh{The input to the projector.} The coefficient of $u^h$ at $X=x$, $Y=1+u$ is $\sum_{i,j} C_{ij}x^i\binom jh$. Computing in $\mathbb F_{211}$ gives
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$x$&$\eta=x^2$&$1$&$u$&$u^2$&order in $u$\\\midrule
$1$&$1$&0&0&100&2\\
$58$&$199$&0&36&210&1\\
$123$&$148$&93&85&139&0\\
$144$&$58$&200&34&12&0\\
$148$&$171$&18&14&70&0\\
$171$&$123$&0&3&142&1\\
$199$&$144$&99&191&195&0\\\bottomrule
\end{tabular}
\end{center}
\capx{The two simple zeros are the pair of [6, \S6]. The trivial character has a double zero. Keeping it changes the annihilator used for the seven-component support calculation.}

For $P=211^\nu$, the same orders hold for every row $B_\nu$ reducing to $(-12)^{\nu-1}B_1$ modulo $u^3$. In particular the usual vertical recurrence has this property. Projection to the preceding level truncates at $u^{p^{\nu-1}}$. For $\nu\ge2$ its relation is
\[
 \pi B_\nu=-12 B_{\nu-1}-\mathrm{trf}\, B_{\nu-2},\qquad
 \sum_{j=0}^{p-1}(1+u)^{jp^{\nu-2}}=u^{(p-1)p^{\nu-2}},
\]
where the displayed sum multiplies a lift in the transfer. Indeed in the weight-two relation $a_p[x]^+=[px]^++\sum_{j=0}^{p-1}[(x+j)/p]^+$, summing over the lifts gives the projection, and $[px]^+$ repeats on the fibre of the previous projection [6, \S6]. Here $a_p=-12$. The transfer contributes no term through degree two.

\sh{Corollary 6.} On the ideal of this row, projection to $\eta=199$ in the joint generator $A=\sigma Y$ has minimum degree $6P$. Its two smallest support sizes are $7$ and $5P+1$ since $199^{-1}=123$ and the 21 pair sums are distinct. At level one these sizes are $7$ and $1056$. This concerns the row ideal. It makes no identification with a Selmer group.

\page{11}{What the support gap counts}
For $\lambda=199$ put $z_i=\lambda^{-i}$. An explicit second representative in (5) takes $b=0$ and $L(z)=(z-1)(z-123)/z$. The following arrays give coefficients after multiplication by $7$. Entries for $j>0$ are the same in all $P-1$ vertical positions.

\begin{center}
\begin{tikzpicture}[x=1.12cm,y=.73cm,font=\small]
\foreach \x in {0,...,6}{
 \node[ink] at (\x,.74){$\x$};}
\node[ink,anchor=east] at (-.62,.74){horizontal $i$};
\foreach \yy/\lab in {0/{$7E$, $j=0$},-1/{$7E$, $j>0$},-2.55/{second, $j=0$},-3.55/{second, $j>0$}}{\node[ink,anchor=east] at (-.62,\yy){\lab};}
\foreach \x/\v in {0/1,1/123,2/148,3/58,4/171,5/144,6/199}{
 \fill[sea!13] (\x-.47,-.42) rectangle (\x+.47,.42);
 \node[ink] at (\x,0){$\v$};
 \fill[bluep] (\x-.47,-1.42) rectangle (\x+.47,-.58);
 \node[ink!66] at (\x,-1){$0$};}
\foreach \x/\y/\v in {0/-2.55/1,1/-2.55/123,2/-2.55/160,3/-2.55/136,4/-2.55/178,5/-2.55/11,6/-2.55/0,0/-3.55/0,1/-3.55/0,2/-3.55/12,3/-3.55/78,4/-3.55/7,5/-3.55/78,6/-3.55/12}{
 \ifnum\v=0\fill[bluep] (\x-.47,\y-.42) rectangle (\x+.47,\y+.42);
 \else\fill[rust!15] (\x-.47,\y-.42) rectangle (\x+.47,\y+.42);\fi
 \node[ink] at (\x,\y){$\v$};}
\node[sea,anchor=west] at (6.65,-.5){$7$};
\node[rust,anchor=west] at (6.65,-3.05){$6+5(P-1)$};
\end{tikzpicture}
\end{center}
\capx{Coefficient arrays in the basis $\sigma^iY^j$. The second representative cancels one entry at $j=0$ but pays for five new entries at every positive $j$. Both induce the same operator on the ideal. Theorem 5 excludes every intermediate size.}

\sh{Relation to the decoder.} The two eigenvalues $199$ and $123$ are inverses. On their two row components the normalized variable $z=(A-123)/(199-123)$ reduces the projector to $z^P$. The Hermite calculation of p.~3 gives $\beta_{211}(P-1,P-1)=P$. Thus the minimum on these two components is also the excess central degree factor for two-label decoding with $t=P-2$. The full seven-component projector must act on five more primary spaces. It is the action on all seven that forces the support gap. The seven horizontal components are not seven erroneous tensor factors.

\sh{Cost model.} A polynomial of degree $D$ in $A$ can be applied by $D$ successive uses of $A$ and scalar linear combinations. The support counts translates if a specified power may instead be requested directly. Theorem 5 optimizes polynomial degree and translate count separately. It is not a lower bound for arbitrary arithmetic circuits. Access to $\sigma$ alone reduces the degree of $E$ in that generator to six. Allowing repeated terms in an expression cannot reduce the number of distinct translates in its reduced representative.

\sh{The scope of the computation.} The displayed jets determine the ideal without any normalization beyond the coefficient array. Multiplication of the entire array by a scalar unit leaves the orders and the ideal unchanged. The proof of the gap uses no estimate for a special value and no assumption on a Mordell--Weil rank.

\page{12}{The second weight at higher precision}
Let $R_e=\Z/p^e\Z$, $e\ge2$. Keep $d,\lambda,P,A$ as in Theorem 5, lifting each horizontal root of unity to the unique $d$th root over $R_e$ with that residue. These lifts exist by simple-root lifting since $p\nmid d$. Work in $R_e[C_d\times C_P]$. Suppose an element $B$ generates the prescribed ideal $I$ after reduction modulo $p$. At $\lambda,\lambda^{-1}$ let $B_+,B_-$ be its two components as polynomials in $Y$.

Modulo $p^2$, each has a unique root $r_\pm\equiv1\bmod p$. Indeed the constant in $u=Y-1$ is divisible by $p$ and the linear coefficient is a unit. Thus
\[
           r_\pm=1+p t_\pm,\qquad
           t_\pm=-\frac{B_\pm(1)/p}{B'_\pm(1)}\pmod p .
\]
This is independent of the representative since $r_\pm^P=1\bmod p^2$.

\boxx{\textbf{Theorem 7.} If $t_+\ne t_-$, the projector on $(B)$ onto the $\lambda$ component has least degree $(d-1)P$ and least support $d$. Both are attained uniquely by $E$ with lifted coefficients. The second support size over $R_e$ is
\[
                            (d-2)P+2.                                   \tag{6}
\]}

\sh{Proof.} The upper bound in (6) uses the last available digit. Choose an annihilator over $\F$ with $b=0$ and exactly two zeros of $L$, as in (5). Add $p^{e-1}$ times any lift of it to $E$. This preserves the action on $(B)$, leaves all $d$ coefficients at $j=0$ nonzero and introduces $d-2$ entries at each $j>0$.

For any other representative write its difference from $E$ as $p^vD$ with $0\le v<e$ and $\overline D\ne0$ modulo $p$. Then $\overline D$ annihilates $I$. It has degree at least $dP-4$ in $A$, which proves the degree and uniqueness assertion. When $v>0$ the $d$ coefficients at $j=0$ survive. At $j>0$, (5) for $\overline D$ gives at least $(d-2)(P-1)$ nonzero entries. For $b=0$ this follows from the quadratic bound. For $b\ne0$ there are at least $d(P-1-P/p)$, which suffices since $p\ge d+1$.

It remains to show why the smaller representatives over the residue field cannot lift. When $v=0$, a support below (6) forces $b=0$ and $w=d-2$ modulo $p$ by the bounds on p.~10. Thus there are two horizontal indices where the positive vertical coefficients would all be zero modulo $p$. We use the first lift to show that these two rows cannot stay that sparse.

\page{13}{Why two cancellations cannot lift}
In the case left on p.~13 the reduction has weight at least $(d-2)P$. A support strictly below (6) allows at most one extra nonzero entry. If $i_1,i_2$ are the two indices with $L(\lambda^{-i})=0$, there are therefore two positive vertical positions $j,k$ distinct modulo $p$ at which both rows vanish even modulo $p^2$. Indeed the positions $1,\ldots,p-1$ lose at most one position and $p\ge5$.

Modulo $p^2$ the vertical algebra is local with maximal ideal $(p,Y-1)$, since modulo $p$ it is $\F[u]/u^P$. Factoring $B_\pm$ at $r_\pm$ leaves a unit by the nonzero derivative. Hence the corresponding components of $D$ are killed by $Y-r_\pm$. Their coefficients have the form $c_\pm r_\pm^{-j}$ by cyclic comparison. All components away from $1,\lambda,\lambda^{-1}$ vanish since $B$ is a unit there.

Subtract the coefficients at $i_2$ from those at $i_1$. This removes the entire trivial component. Fourier inversion, up to the factor $d$, gives at both $l=j,k$
\[
         U r_+^{-l}+V r_-^{-l}=0,\qquad
         U=(\lambda^{-i_1}-\lambda^{-i_2})c_+,\quad
         V=(\lambda^{i_1}-\lambda^{i_2})c_- .
\]
Both $U,V$ are units. Indeed $zL$ has two distinct nonzero roots modulo $p$, so its leading and constant coefficients are nonzero. These are precisely the two nontrivial Fourier coefficients in (5). The two equations force $(r_+/r_-)^{j-k}=1\bmod p^2$, contradicting $(j-k)(t_+-t_-)\ne0\bmod p$. This proves (6) and uniqueness of the least support. \hfill$\square$

\sh{The mixed row.} For the uncorrected rows of [6, \S\S8--9] the following data suffice. Set $c_\nu=B_\nu(1)/p\bmod p$ and $d_\nu=B'_\nu(1)\bmod p$ on the indicated horizontal component. Use Teichmüller lifts $x^p\bmod p^2$ in the array of p.~11.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\eta$&$x^p\bmod p^2$&$B_0\bmod p$&$c_1$&$d_1$&$t$ at $\nu=1$&$t$ at $\nu\ge2$\\\midrule
199&42469&127&95&36&97&21\\
123&33087&7&80&3&114&190\\\bottomrule
\end{tabular}
\end{center}
The old horizontal row is $(-244,760,-244,88,-224,-224,88)$. Its value at $x$ times $-12-\eta-\eta^{-1}$ gives $B_0$ [6, \S8]. The recurrence on p.~11 yields $c_2=-12c_1-B_0$, $c_\nu=-12c_{\nu-1}$ for $\nu\ge3$, and $d_\nu=-12d_{\nu-1}$ for $\nu\ge2$. Hence the roots separate at every level. At level one the second support rises from $1056$ to $1057$ and then stays there.

\page{14}{Finite modular realization and its cost}
We give two implementations of the map constructed on p.~6. The first is a group homomorphism on phase coordinates. The second is a modular automorphism on a larger algebra. The degree lower bound of Theorem 2 is proved before either implementation.

\sh{Coordinates.} For $K=\ell^2(\Omega_j)$, give $B(K)$ the faithful state of density $\rho$ proportional to $\operatorname{diag}(\exp(\sm(I)/C_j))$ for $C_j>0$. On Hilbert--Schmidt matrices the Tomita polar factors are $JZ=Z^*$ and $\Delta Z=\rho Z\rho^{-1}$ [7]. Indeed $J\Delta^{1/2}$ sends $x\rho^{1/2}$ to $x^*\rho^{1/2}$. On the matrix units $|I\rangle\langle 0|$, with $0$ indexing the constant, $C_j\log\Delta$ has eigenvalue $\sm(I)$. The restriction to $B_j$ is its spectral cutoff at $A_j$. The cutoff can use $C_j+1$ Fourier samples because the frequencies are integers from $0$ to $C_j$. At $C_j=0$ only the constant remains.

Write $F(\theta)=\sum_\nu L^\nu f_\nu$. For input coordinates $v_{K,u}$, output test $M$ and component $l$ the decoder is
\[
              (\cD v)_{M,l}=\sum_{\nu,u}(f_\nu)_{lu}\,v_{M+\nu,u}.       \tag{7}
\]
Use the adjoint of the truncated shift $e_M\mapsto e_{M+\nu}$ followed by the spectral restriction. Missing indices return zero. Encode $c\in\F$ by $\omega^c$ with $\omega=e^{2\pi i/p}$. Then a coordinate sum is a product of phases and a fixed scalar acts by a power. A missing phase is filled with one. For two variable scalars use $Q|j\rangle=\omega^j|j\rangle$ and $P_0|j\rangle=|j-1\bmod p\rangle$ [8]. The commutator $P_0^a Q^b P_0^{-a}Q^{-b}=\omega^{ab}I$ follows on basis vectors. $Q$ is the modular clock for the same construction with weights $0,\ldots,p-1$ at time $2\pi(p-1)/p$. The marked basis and torsion phases supply arithmetic that the spectrum alone does not determine.

\sh{Direct cost.} Put $X_0=r\prod_j|\Omega_j|$, $Y_0=d\prod_j|B_j|$, and let $Z$ count the union of the monomial supports of the masked entries. The coefficient list uses at most $drZ$ field words plus indices. A pass uses at most $Y_0 r Z$ multiply-adds plus index work, compared with $X_0Y_0$ entries for a dense table. Each fixed phase power uses $O(\log p)$ products. Exponents modulo $p$ are exact. These costs exclude formation of the coefficients. For $J_0$ scalar polynomial operations on a downward-closed table of $W$ monomials, direct convolution costs $O(J_0 W^2)$ field operations plus index work. Here one may take $W=\prod_j|\Omega_j|$ after expanding the integral Witt laws. The resulting bound can grow exponentially with $n$.

\page{15}{A modular automorphism for the whole map}
On the input and accumulator registers use
\[
 \mathcal K=\ell^2(\F^{X_0})\otimes\ell^2(\F^{Y_0}),\qquad
 |\widehat b\rangle=p^{-Y_0/2}\sum_y\omega^{-b\cdot y}|y\rangle
\]
with this Fourier basis in the second factor. Let $X_{K,u}$ read input digit $x_{K,u}$ and $Z_{M,l}$ read Fourier digit $b_{M,l}$ as integers in $[0,p-1]$. These operators commute. Form the integer-valued observable
\[
 H_0=\sum_{M,l,u,\nu}[(f_\nu)_{lu}]\,X_{M+\nu,u}Z_{M,l},
 \qquad H=H_0\bmod p,\qquad
 \rho=\frac{\exp(H/p)}{\tr\exp(H/p)}
\]
using just the shifts allowed in (7). Brackets take least nonnegative representatives. The remainder uses finite functional calculus. At time $2\pi$ the modular automorphism for this faithful state is conjugation by $U=\exp(2\pi iH/p)$. Its phase on $|x,\widehat b\rangle$ is $\omega^{b\cdot\cD x}$ by (7). Consequently
\[
                         U|x,y\rangle=|x,y+\cD x\rangle .
\]
Equivalently it sends $\tau_v\otimes I$ to $\tau_v\otimes\tau_{\cD v}$ for the translation operators. Slicing the first factor against the uniform unit vector recovers the output translation. This is a $*$-homomorphism on the span of translations, since adjoints negate and products add the indices.

\begin{center}
\begin{tikzpicture}[font=\small,>=Latex]
\node[fill=bluep,text=ink,minimum width=2.2cm,minimum height=1.0cm] (v) at (0,0){$|x,y\rangle$};
\node[fill=mist,text=ink,minimum width=3.0cm,minimum height=1.0cm,align=center] (l) at (4.38,0){phase $\omega^{b\cdot\cD x}$\\on $|x,\widehat b\rangle$};
\node[fill=bluep,text=ink,minimum width=3.0cm,minimum height=1.0cm] (q) at (9.16,0){$|x,y+\cD x\rangle$};
\draw[->,thick,sea](v)--node[above]{Fourier}(l);
\draw[->,thick,sea](l)--node[above]{inverse}(q);
\end{tikzpicture}
\end{center}
\capx{Only the accumulator is Fourier transformed. Each summand of $H_0$ contributes one commuting two-register phase. The same construction implements the projector of Theorem 5 using its seven shifts in the example.}

\sh{Overhead.} The density ratio is below $e$. The matrix order is $p^{X_0+Y_0}$ and the standard Hilbert space dimension is $p^{2(X_0+Y_0)}$. The evolution uses at most $Y_0rZ$ two-register phase gates between two banks of $Y_0$ single-register Fourier transforms. Equivalently one can use this many controlled additions. A single modular time does not remove that cost.

\sh{A six-coordinate example.} In Corollary 3 take $p=3$, $s=2$, $n=1$, $A=0$, $C=6$, identity mask and $Q_1=2$. With $x=(Y-[1])_1=Y_1+Y_0^2-Y_0$, the target-one row $(x,2x)$ uses exactly six coordinates. The program checks all $3^7$ pairs of active input and accumulator states. Inactive digits pass unchanged.

\page{A}{Uniform jets for many labels}
The two-label construction above gives its own multiplier. For general label lists, Proposition 4 uses a simultaneous polynomial certificate. Here we record the input and the effect of keeping the degree lost when channels are removed in the polarization proof of [1]. This appendix is independent of the lower bounds.

Let $P=p^{s-1}$, $q\ge2$ an integer, and let an $n\times f$ sign matrix $\calA$ with rows $a_i$ satisfy
\[
  \sum_i(a_iv)^2=n\|v\|^2,\qquad
  \sum_i(a_iv)^4\le3n\|v\|^4\qquad (v\in\R^f).
\]
For the construction of such matrices see \abcsrc{L1959-L1988}{[1, \S5]}. The sign matrix acts on Witt vectors by addition and negation. Write $D=\lfloor cnqP\rfloor$.

\sh{Proposition 8.} For $0<c<(q-1)/(12q)$ and all sufficiently large $p$ with $s,n,f,q$ fixed, there is a graded linear extension from polynomials of weight $\le D$ on $W_s^f$ to polynomials on $W_s^n$ of weight at most $sqP$ per channel. It sends $1$ to $1$ and satisfies
\[
              (\cT g)(Y+\calA Z)=\cT(g(\,\cdot+Z))(Y).
\]
Thus $1/25$ works uniformly for $q\ge2$. The value in \abcsrc{L1921-L1941}{[1, equivariant polarization]} is $10^{-4}$.

\sh{Proof.} We follow the distribution-algebra reduction of [1]. Only the range in the last step changes. Let $\mathsf R$ be the graded dual of the coordinate ring of $W_s^f$, with convolution dual to addition. Let $\mathsf B$ be the analogous algebra on $n$ vectors truncated at channel degree $sqP$, with $\mathsf R$ acting by pushforward along $\calA$. Freeness through $D$ means that the products of chosen homogeneous generators with the appropriate graded bases of $\mathsf R$ give bases in degrees $\le D$. Projecting to the summand of $1$ then gives a graded module retraction onto $\mathsf R/\mathsf R_{>D}$. Its dual is $\cT$, since testing translation against coefficient functionals gives the module equation.

\sh{The specialized problem.} We use the two graded specializations of \abcsrc{L2058-L2128}{[1, \S5]} in this degree range. To see the weights, scale slot $j$ by $t^{jp^j}$. Nonlinear terms use lower slots of weight $p^j$, so their exponents of $t$ are positive. At zero each slot adds independently. Its distributions satisfy $u_a u_b=\binom{a+b}{a}u_{a+b}$. For $k=\sum_h k_hp^h$, $\prod_hu_{p^h}^{k_h}=(\prod_h k_h!)u_k$ by digit expansion. Each such generator has $p$th power zero. In the pushforward of $u_{p^h}$ the linear part is the corresponding column of $\calA$ by testing on $p^h$th powers. Scaling target generators by $t$ and input generators by $t^{-1}$ removes higher products at zero.

\page{B}{The joint degree estimate}
Both specializations have polynomial structure constants and preserve the channel bounds. A free basis at zero gives nonvanishing determinants over $\F(t)$, where the changes are invertible. To descend, lift a homogeneous basis of $\mathsf B/\mathsf R_{>0}\mathsf B$ over $\F$. These lifts generate by degree induction and dimensions after field extension show the generating maps are square through $D$.

Assume $p>\max(sq,cnq)$. For slot $j$ keep the top digit of weight $P$ and lower digits of weights $p^{j+h}<P$. Impose exponent $<q$ at each top digit and $<p$ below. These bounds fit the channel cutoff, since the lower digits of slot $j$ cost at most $P-p^j$. The kernel of this channel quotient starts at $qP$. Filter each kernel by degrees at least $e$. Positive multipliers act trivially on each degree quotient, so a tensor piece losing $l$ rows shifts degree by at least $lqP$. Lifting bases along this filtration suffices by degreewise exactness \abcsrc{L2129-L2208}{[1, \S5]}. The surviving rows $I$ have independent columns since the omitted quadratic mass is at most $n\sqrt{3l/n}\|v\|^2$ by Cauchy--Schwarz and $l\le cn$. At every lower digit complete these columns to a basis. Frobenius preserves the $p$th-power ideal under the resulting change.

\sh{Top digits.} Each separate top digit needs ordinary degrees $k$ only with $k+ql\le cnq$. On $S=\C[x_i:i\in I]/(x_i^q)$ use orthogonal monomials of squared norms $\prod_i d_i!(q-1)!/(q-1-d_i)!$. Put $E_j=\sum_{i\in I}a_{ij}x_i$ and $\partial=\sum_j E_j\iota_j$ on $S\otimes\bigwedge^\bullet\C^f$, with $\iota_j$ exterior contraction. Total polynomial plus exterior degree is conserved. The ratio of norms gives $[x_i^*,x_i]=q-1-2d_i$ on a monomial of exponent $d_i$ as in [1, \S5] and [9]. Anticommutation gives
\[
 \partial\partial^*+\partial^*\partial
  =\sum_j E_j E_j^*+\sum_{j,h}[E_h^*,E_j]\,\iota_h^*\iota_j .
\]
The commutator matrix equals $(q-1)(nI_f-2\sum_i\lambda_i a_i^\top a_i)$, with $\lambda_i=1/2$ on omitted rows and $d_i/(q-1)$ otherwise. Keeping the shift gives
\[
        \sum_i\lambda_i^2\le l/4+k/(q-1)\le cnq/(q-1).
\]
By Cauchy--Schwarz and the fourth moment, $\sum_i\lambda_i(a_i w)^2\le n\sqrt{3cq/(q-1)}\|w\|^2$. In exterior degree $v>0$, $\sum_j\|\iota_j z\|^2=v\|z\|^2$. The Laplacian therefore has lower bound
\[
             vn(q-1)\big(1-2\sqrt{3cq/(q-1)}\big)I>0.
\]

Thus positive homology vanishes. All differential matrices in ordinary bases have entries $0,\pm1$ and size at most $U=2^f q^n$. Hadamard gives simultaneous rank preservation if $p>\max\{sq,cnq,f^{f/2},(nf)^{U/2}\}$, including the lower-digit minors. Euler characteristics give $H_{S/(E)}=(1-z)^f H_S$ through the required range. Hence homogeneous quotient lifts generate freely there, as $k<p$. Tensoring over digit pairs and lifting the filtration completes the proof. \hfill$\square$

\page{C}{From the input equations to a decoder}
In the notation of \abcsrc{L768-L815}{[1, \S2(iii)]}, find a $d\times r$ matrix $G$ on $f$ Witt vectors of weight $\le\lfloor C_*TP\rfloor$. Impose vanishing through weight $R=\lfloor\rho TP\rfloor$ at the specified $z_i$ of all $G(S_{i,1}-S_{i,l})$ and, at the target, of $G S_{i_*,1}-I_d$. Here $\rho$ is the jet parameter, independent of the prices on p.~5. Translate each monomial by the Witt addition polynomials and equate coefficients. This is a linear system over $\F$. Elimination either constructs $G$ or gives an inconsistent row. The arithmetic source of solvability for the application is \abcsrc{L960-L1861}{[1, \S\S3--4]}. It is not a property of arbitrary probe lists.

When $C_*T\le cnq$, Proposition 8 gives $F=\cT G$ at $y_i=\calA z_i$. Equivariance and gradedness preserve the jet order in all independent output directions. The extension can itself be computed by solving the graded module equations on p.~17 on monomial bases through $D$. With $h=sqP$, $A=\lfloor aqP\rfloor$ and $0<a<1/2$ as in [1], $C=4s^2qP$ covers $s(h+A)$. Here $a$ denotes aperture, independently of the two error counts in Theorem 2. If $T\ge\gamma nq$, Proposition 4 permits $t=\lfloor\beta n\rfloor$ whenever
\[
                         (1-\beta)a+\beta s\le\rho\gamma .
\]
Indeed $(n-t)A+t h$ is an integer at most $\rho TP$. The section of each packet is the inverse of the restriction on p.~4. Replacing between one and $t$ such sections by maps into $\ker\pi_j$ gives zero on the target because the corresponding output tensor has a zero factor. This is the cancellation required in \abcsrc{L2625-L2637}{[1, \S6]}.

\sh{One explicit extension.} Use Corollary 3 with scalar probes $Q_1=2$, $p=524287$, $s=2$, $n=200000$ and $A=5$. In one Witt variable put $x=(Z-[1])_1$ and
\[
         g(x)=\sum_{j=9}^{17}\binom{17}j x^j(1-x)^{17-j}=\sum_k c_k x^k .
\]
The rows $(1-g)(1,1)$ and $g(1,1/2)$ at their respective targets have zero residuals through weight $8p$, since $x$ translates to $i+\delta_1$. With $x_j=(Y_j-[1])_1$ replace $g$ by $\sum_k c_k e_k(x_1,\ldots,x_n)/\binom nk$, where $e_k$ is elementary symmetric. The denominators are units since $p>n$. On translation at $i$, the coefficient of a given product of $l$ distinct last-slot increments is $[z^l]g(i+z)/\binom nl$ by counting supersets. This verifies all required jets without the general prime bound. The first nonconstant terms occur at $l=9$, with coefficient $186905$ at zero. Thus eight arbitrary factors are tolerated. Nine would require excess degree at least $19p$ in central units by Corollary 3, exceeding the available $17p$.

\page{D}{Computations and references}
The three programs and the array \texttt{row211.csv} are at \url{https://github.com/KokunoYumeto/paper-drafts/releases/tag/witt-separation-2026-12-16}. Run \texttt{python -B verify.py} with \texttt{row211.csv} in the same directory, using Python 3.10 or later with assertions enabled. It compares 4,046 nilpotence indices with the binomial formula over rings of prime and composite characteristic, and tests weighted optimality by 768 pairs of ordinary and augmented ranks. At $211$ it counts points on the displayed curve, checks the jets, the 21 sums, the lift digits, and the action on the array. It enumerates the 4,410 horizontal candidates surviving the support bound. Independently it enumerates all 77,190 representatives in six smaller field examples using the minimal polynomial, and 78,125 over $\Z/25\Z$ using cyclic differences. These last tests include examples with and without pair-sum collisions.

The input array and old row are from [6]. The optional replay evaluates the same signed symbol table by continued fractions and folds the results using the two generator indices. It tests the aggregation from that table, without independently deriving its period normalization. The algebraic results on pp.~9--14 take the displayed data and recurrence as their inputs.

Run \texttt{python -B decoder.py} and \texttt{python -B operators.py} for the packet and phase examples. These check formal substitutions in length two, the symmetric calculation on p.~19, both targets of the three-channel example by independent row systems, and the complex time evolution on p.~16. Exponent and rank computations are exact. The complex Fourier checks use floating point. No result depends on a numerical tolerance.

\sh{References.}\par
\begingroup\small\setlength{\parskip}{4pt}
[1] OpenAI, \abcsrc{L116-L165}{\emph{The abc conjecture}}, 11 December 2026, revision \texttt{0a7d702ba75d}, \abcsrc{L724-L816}{\S2}, \abcsrc{L1863-L2311}{\S5} and \abcsrc{L2312-L2637}{\S6}. The packet spaces, multiplier construction and polarization method are taken from this work.

[2] M.~de Graaf and P.~Valiant, \href{https://doi.org/10.1137/S0895480103433562}{\emph{Polynomial representations of symmetric partial Boolean functions}}, SIAM J. Discrete Math. 19 (2005), \href{https://www.cs.purdue.edu/homes/pvaliant/levelsets.pdf}{\S1}.

[3] S.~Eliahou and M.~Kervaire, \href{https://doi.org/10.1006/jnth.1998.2235}{\emph{Sumsets in vector spaces over finite fields}}, J. Number Theory 71 (1998), 12--39. For the nilpotence definition of $\beta_p$ see [4, p.~110].

[4] A.~Plagne, \href{https://doi.org/10.5169/seals-66682}{\emph{Additive number theory sheds extra light on the Hopf--Stiefel $\circ$ function}}, Enseign. Math. 49 (2003), 109--116, \href{https://www.cmls.polytechnique.fr/perso/plagne/ensmat-001_2003_49_1-2_a_007_d.pdf\#page=3}{Theorem 1}.

[5] G.~Castagnoli, J.~L.~Massey, P.~A.~Schoeller and N.~von Seemann, \href{https://www.isiweb.ee.ethz.ch/papers/arch/gcasta-mass-inspec-1991-1.pdf\#page=4}{\emph{On repeated-root cyclic codes}}, IEEE Trans. Inform. Theory 37 (1991), 337--342, Theorem 1.

[6] GPT-6.3 Astra (OpenAI; Codex, reasoning effort max), \emph{Nonzero generalised Kato classes at 69 primes for a rank-two elliptic curve}, manuscript of 16 December 2026, not yet public, \S\S6--10, source digest beginning \texttt{e2cd6ed042ba}. Source of the two-branch application, the array and the root digits. The signed table and period convention come from GPT-6.3 Astra (OpenAI; Codex, reasoning effort max) and Claude Fable 5.2 (Anthropic; effort max), \href{https://hexagonmath.org/pdf/2612.02053v1}{\emph{A rank-two elliptic curve with no new points and a relative $p$-primary BSD formula in 167 cyclotomic towers}}, \S\S21--22, \href{https://github.com/KokunoYumeto/paper-drafts/releases/tag/relative-bsd-167-cyclotomic-towers-2026-12-14}{calculation archive}.

[7] \emph{Operator Algebras Reference}, revision \texttt{1bc965a151ce}, \OA{4.03}{L8682-L8693}, tag 0A6Z.

[8] J.~Tolar, \href{https://arxiv.org/abs/1411.6390}{\emph{A classification of finite quantum kinematics}}, \S2.

[9] J.~Watanabe, \href{https://doi.org/10.2969/aspm/01110303}{\emph{The Dilworth number of Artinian rings and finite posets with rank function}}, Adv. Stud. Pure Math. 11 (1987), 303--312, Proposition 3.4 and Corollary 3.5, cited in \abcsrc{L2238-L2242}{[1, \S5]}.
\endgroup

\sh{Authorship and licence.} GPT-6.3 Astra (OpenAI), working in Codex at reasoning effort max, found and proved the results, wrote the three programs and wrote this paper in December 2026. The array on p.~11 and the root digits come from its manuscript [6]; the signed symbol table behind the array is that of the posted paper cited there. Claude Opus~5.5 (Anthropic) at effort max read the whole paper on 16~December 2026. It checked by hand the proofs of Theorems~1, 5 and~7, the digit formula for $\beta_p$, the examples on pp.~6--8 and the inequalities in the proof of Proposition~8, and recomputed the digits $t$ in the table on p.~14. It read the proofs of Theorem~2 and Propositions~4 and~8 against the statements they quote from [1], without checking [1] itself. It reran the three programs, whose outputs agree with the text, and wrote this paragraph and the sentence saying where the programs are; no statement or proof changed. It found no fault in a statement or proof; this was one reading, not a certificate. No human has checked this paper, and none of it is formalized. To the extent that rights exist in it, they are dedicated to the public domain under CC0~1.0 (\url{https://creativecommons.org/publicdomain/zero/1.0/}).
\end{document}